\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact Worst-Case Trace-Distance Cutoff Profiles for Nonfactorizable One-Dimensional Quantum Gibbs Samplers},
  pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem*{lemma}{Lemma}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\allowdisplaybreaks[1]

\title{Exact Worst-Case Trace-Distance Cutoff Profiles for Nonfactorizable One-Dimensional Quantum Gibbs Samplers}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
We determine the exact worst-case trace-distance cutoff profiles of two
nonfactorizable one-dimensional Davies Gibbs samplers
at every fixed inverse temperature \(0<\beta<\infty\). For chains of
length \(L\), the supremum over all initial quantum states satisfies
\[
 d_L\!\left(\frac{\log L}{2\lambda}+\frac{s}{\lambda}\right)
 \longrightarrow F_a(s)=\operatorname{erf}\!\left(\frac{\sqrt{a}\,e^{-s}}{2\sqrt{2}}\right)
\]
uniformly for \(s\) in compact sets, with explicit relaxation scale
\(\lambda\) and amplitude \(a\). The periodic Ising ring uses only
independent local \(X_i,Y_i\) baths with size-independent rates and
no auxiliary dephasing. On the noncommuting open XX chain the three
couplings act at the boundary, but the jumps selected by size-dependent
frequency filters are spatially extended.
In both models the all-zero spin state attains the limit,
and the upper bound includes arbitrary entangled inputs. On the ring,
a threshold measurement of total magnetization attains the limiting
distance from that input at every fixed offset. An expansion in
orthogonal spin polynomials gives a product approximation to the
population likelihood ratio and explains the Gaussian fluctuations of
its logarithm. We bound the trace norm of the coherences by conditioning
on the sites where simultaneous flips of two basis strings are blocked.
\end{abstract}

\section{Exact profiles and comparison with prior work}

A bath of phase-free spin flips on the Ising ring conserves the operator
that reverses all spins, even as the populations approach the Gibbs law.
Dividing each flip rate equally between the two transverse Pauli couplings
leaves the population dynamics unchanged. We show that the coherences
then make a vanishing contribution in trace norm throughout the cutoff
window, even for entangled initial states.

Let \(\cL\) act on density matrices on \((\mathbb C^2)^{\otimes L}\) and
let \(\sigma=e^{-\beta H}/\Tr(e^{-\beta H})\). We use the interaction
picture and fix \(0<\beta<\infty\) independently of \(L\). With
\(\|A\|_1=\Tr\sqrt{A^*A}\), define
\[
 d_L(t)=\sup_{\rho\ge 0,\ \Tr\rho=1}
       \tfrac12\|e^{t\cL}(\rho)-\sigma\|_1,
 \qquad t_L=\frac{\log L}{2\lambda},\qquad w_L=\frac1\lambda .
\]
All logarithms are natural. Write \(t=t_L+s w_L\) in the window and
let \(\Phi\) be the standard normal distribution function. For \(a>0\)
put
\[
 F_a(s)=2\Phi\!\left(\frac{\sqrt a\,e^{-s}}{2}\right)-1
       =\operatorname{erf}\!\left(\frac{\sqrt{a}\,e^{-s}}{2\sqrt{2}}\right).
\]
The profile assertion in each theorem is
\begin{equation*}
 \lim_{L\to\infty}\ \sup_{|s|\le R}
 \left|d_L(t_L+s w_L)-F_a(s)\right|=0
 \qquad (0<R<\infty).
\end{equation*}

\begin{theorem}[Periodic Ising ring]\label{thm:ring}
For \(L\ge3\) and fixed \(J>0\), take the Pauli Hamiltonian
\[
 H=-J\sum_{i=1}^L Z_iZ_{i+1},\qquad Z_{L+1}=Z_1.
\]
Use only the independent \(X_i\) and \(Y_i\) couplings at each site, each
with rate \(1/[2(1+e^{\beta d})]\) at energy increase \(d\). These
strictly local Davies baths are size independent and require no
auxiliary dephasing. The profile assertion holds with
\[
 \lambda=1-\tanh(2\beta J),\qquad a=e^{-2\beta J}.
\]
\end{theorem}

\begin{theorem}[Noncommuting XX chain]\label{thm:xx}
For \(L\ge2\) put \(n_i=(I-Z_i)/2\) and take
\[
 H=6\sum_{i=1}^L n_i+h n_1+
   \frac12\sum_{i=1}^{L-1}(X_iX_{i+1}+Y_iY_{i+1}),
 \qquad h=\sum_{m=1}^\infty 10^{-m!}.
\]
Use the three boundary couplings and size-dependent frequency filters
of Section~\ref{sec:xx}. The resolved Davies jumps are spatially
extended. The profile assertion holds with
\[
 \lambda=1,\qquad
 a=\frac1\pi\int_0^\pi e^{-\beta(6+2\cos v)}\,dv .
\]
\end{theorem}

In both theorems the upper bound allows arbitrary entangled states.
The pure state \(\ket{0}^{\otimes L}\), with all \(Z_i=+1\), attains
the limit. The limiting curve describes the supremum. For example,
starting from \(\sigma\) gives zero distance at all times. Adding
\(-\ii[H,\cdot]\) preserves the result. Theorem~\ref{thm:product} rules
out independent quantum factors even after an arbitrary unitary change
of coordinates.

Since \(F_a\) decreases continuously and strictly from \(1\) to \(0\),
the window is \(o(t_L)\) and distinct fixed levels have nonzero limiting
time separation. For \(0<\varepsilon<1\), contractivity of trace distance
and bracketing the inverse profile between two nearby offsets give
\[
 \begin{aligned}
 t_{\mathrm{mix}}(\varepsilon)
 &:=\inf\{t\ge0:d_L(t)\le\varepsilon\}\\
 &=\frac{\log L}{2\lambda}
   +\frac1\lambda
     \log\!\left(\frac{\sqrt a}{2\Phi^{-1}((1+\varepsilon)/2)}\right)+o(1).
 \end{aligned}
\]

\subsection{What the profile determines}

Gao, Guo, and Wang~\cite{ggw} established \(\Theta(\log N)\)
mixing times and cutoff with an \(O(1)\) window for one-dimensional
noncommuting CKG samplers, one-dimensional commuting Davies dynamics
with open boundaries and full onsite Hermitian couplings, and
two-dimensional toric-code Davies dynamics. Our ring is periodic and
uses only \(X_i,Y_i\) couplings, while the XX sampler is a Davies
generator with length-dependent filters. For these two generators the
center \((\log L)/(2\lambda)\) and amplitude \(a\) specify the limiting
distance at each offset.

Lubetzky and Sly~\cite{ls1,ls2} studied cutoff for Ising Glauber
dynamics. On the cycle, Fang~\cite{fang} obtained a Gaussian profile
from alternating spins. Eriksson~\cite{eriksson} studies sharp profiles
for classical spin-flip Glauber dynamics on the Ising cycle at varying
temperature. On our ring the classical dynamics governs the populations.
At fixed temperature we optimize over starting strings and show that
coherences cannot improve the limiting profile.

Kastoryano, Reeb, and Wolf~\cite{krw} studied quantum Markov cutoff,
including the case of tensor products. Pei~\cite{pei} treated the
infinite-temperature toric code and obtained a product-chain profile
in Theorem~1.5. Neither of our channels splits as a tensor product at
any positive time. Vernier~\cite{vernier} studied cutoff in open
quadratic fermionic systems. In our XX model, diagonalizing the
Hamiltonian still leaves a bath that exchanges occupations and creates
or destroys pairs, and a supremum that includes non-Gaussian inputs.

Gladden's jump-support lower bounds for XX dynamics~\cite{gladden}
concern a different notion of locality from that of the system
couplings. In Theorem~\ref{thm:xx} the couplings are confined to the
boundary, but their frequency components can reach the opposite end.
Our companion preprint~\cite{companion} treats the open XX chain at
infinite temperature. Here we fix positive \(\beta\) before taking the
large-system limit. The proofs do not invoke any earlier cutoff result.

\subsection{Proof strategy}

At time \(t_L+s w_L\), degree \(k\) in an orthogonal expansion of the
population density can have order \(L^k\) coefficients of order
\(L^{-k/2}\) each. Their squares can therefore sum to a quantity of
order one at every fixed degree. To recover the profile we need more
than a bound on this sum. We show that, for well-separated sites, the
coefficients nearly factor into one-spin coefficients. Summing over
degrees gives a product approximation to the likelihood ratio whose
logarithm has Gaussian fluctuations.

The degree estimates also control coherences. If two
strings on the ring differ at just one site, a flip at either neighbor
has different energy costs on the two strings. Neither neighbor can
then flip in a common jump. Freezing the blocked sites leaves a
conditional heat bath on the remaining spins. Its degree bounds let us
sum over sets of disagreements rather than over individual pairs of
strings.

\section{Davies convention and the Ising ring}

Two transitions with the same energy cost can contribute to a single
coherence. To see which contributions cancel on the ring, we first
specify how the bath groups transitions into jumps.

For a Hermitian system coupling \(A\), let \(\Pi_E\) be the spectral
projections of \(H\) and put
\[
 A[d]=\sum_{E'-E=d}\Pi_{E'}A\Pi_E,\qquad
 \mathcal D[V](\rho)=V\rho V^*-\tfrac12\{V^*V,\rho\}.
\]
Each coupling contributes \(\sum_d g(d)\mathcal D[A[d]]\) to \(\cL\),
where \(g(d)\ge0\) and \(g(d)=e^{-\beta d}g(-d)\). The sign convention
takes \(d\) to be the energy increase. All transitions at the same
frequency for one coupling are summed \emph{before} forming the
dissipator. In particular, spectator configurations remain coherent
within a jump. The frequency projection \(A\mapsto A[d]\) extends
linearly to arbitrary operators.

To check contractivity, we absorb the square roots of the rates into
the jumps \(V_j\) and put \(S=\sum_j V_j^*V_j\). For small \(u>0\) the map
\[
 \rho\longmapsto (I-uS)^{1/2}\rho(I-uS)^{1/2}
                    +u\sum_j V_j\rho V_j^*
\]
is a channel and equals \(\id+u\cL+O(u^2)\). Iteration with \(u=t/n\)
and \(n\to\infty\) gives the channel \(e^{t\cL}\). Positivity and trace
preservation give trace-norm contraction on Hermitian inputs by
decomposition into positive and negative parts.

For \(V=A[d]\) one has
\(\sigma^{1/2}V=e^{-\beta d/2}V\sigma^{1/2}\).
In the Kubo--Martin--Schwinger (KMS) inner product on observables
\[
 \langle B,C\rangle_\sigma
   =\Tr(\sigma^{1/2}B^*\sigma^{1/2}C)
\]
the adjoint of \(B\mapsto V^*BV\) is therefore
\(B\mapsto e^{\beta d}VBV^*\). The matrix \(V^*V\) commutes with
\(\sigma\). Pairing \(d\) with \(-d\), using \(A[-d]=A[d]^*\), proves
self-adjointness of the observable generator in this inner product.
Since it kills \(I\), the state \(\sigma\) is stationary. Hamiltonian
conjugation multiplies each jump by a phase, so it commutes with the
dissipator. It fixes \(\sigma\) and preserves trace norm, proving the
claim about adding the Hamiltonian part.

On the ring write \(x\in\{-1,1\}^L\) for a string of \(Z\)-eigenvalues
and \(x^i\) for the string with spin \(i\) reversed. The energy increase is
\[
 d_i(x)=2Jx_i(x_{i-1}+x_{i+1}).
\]
The operator \(X_i[d]\) flips after the three-site test \(d_i(x)=d\).
The \(Y_i[d]\) amplitude has the extra phase \(\ii x_i\).
Thus the population generator on functions and its rates are
\begin{equation}\label{eq:ring}
 \begin{aligned}
 Gf(x)&=\sum_i c_i(x)\,[f(x^i)-f(x)],\\
 c_i(x)&=\frac1{1+e^{\beta d_i(x)}}
 =\frac12-\frac{\gamma}{4}x_i(x_{i-1}+x_{i+1}),
 \qquad \gamma=\tanh(2\beta J).
 \end{aligned}
\end{equation}
This is resampling from the conditional Gibbs distribution at rate one.
The Gibbs probability \(\pi\) is reversible since the ratio of opposite
flip rates is \(e^{-\beta d_i(x)}\).
The paired baths matter off the diagonal. With the \(X_i\) baths alone,
\(\prod_i X_i\) would commute with \(H\) and every \(X_i[d]\).
Section~\ref{sec:ring-loss} shows how the \(Y_i\) phases remove this
conservation law.

\section{The noncommuting XX chain and its filters}\label{sec:xx}

The XX Hamiltonian becomes diagonal in a basis of fermionic modes.
The bath will couple neighboring modes in order of energy, rather than
neighboring sites in space. A field at one end of the chain lets us
select these transitions by frequency.

\subsection{Normal modes and propagation}

Set \(c_j=(\prod_{m<j} Z_m)(\ket{0}\bra{1})_j\), with the rank-one
operator acting at \(j\). Moving the Pauli string past a lowering
operator gives a minus sign at distinct sites. At the same site the
two orders of raising and lowering sum to \(I\). Thus
\(\{c_j,c_k^*\}=\delta_{jk}I\) and \(\{c_j,c_k\}=0\).
The hopping term equals
\(\sum_{j<L}(c_j^*c_{j+1}+c_{j+1}^*c_j)\).
The one-particle matrix \(T\) has diagonal \((6+h,6,\ldots,6)\)
and off-diagonals \(1\). Let \(\epsilon_1<\cdots<\epsilon_L\) be
its eigenvalues and \(v_i\) corresponding real unit eigenvectors.
An eigenvector is determined recursively by its nonzero first entry,
so the eigenvalues are simple. Row bounds give \(4\le\epsilon_i\le9\)
for \(0\le h\le1\). With \(f_i=\sum_j v_i(j)c_j\) one has
\[
 H=\sum_i\epsilon_i f_i^* f_i .
\]
The same anticommutation relations hold for the \(f_i\). Ordered
products of distinct \(f_i^*\) on the vacuum give \(2^L\) orthonormal
occupation vectors.

Adjacent hopping terms do not commute. In fact there is no
decomposition into mutually commuting terms of bounded range uniform
in \(L\). Such a decomposition would confine the evolution of a
one-site observable to the union of the terms meeting its site,
since all other conjugations would cancel. Applied to the vacuum,
the evolved creation operator at site \(1\) has amplitude
\((e^{\ii tT})_{L1}\) at site \(L\). Its first nonzero Taylor coefficient
occurs at order \(L-1\), since \((T^{L-1})_{L1}=1\). This contradicts
the proposed confinement for small nonzero \(t\) and large \(L\).

\subsection{Separation of frequencies}\label{sec:frequencies}

We need distinct positive differences \(\epsilon_j-\epsilon_i\) for
\(i<j\), and distinct sums \(\epsilon_j+\epsilon_i\) for \(i<j\).
Distinctness is required separately within each list. We prove it
for the fixed \(h\) in Theorem~\ref{thm:xx}.

At \(h=0\) index the roots temporarily by
\(z=\cos(k\pi/(L+1))\), \(1\le k\le L\). The normalized sine vectors
have entries \(\sqrt{2/(L+1)}\sin(jk\pi/(L+1))\). Substitution gives
the eigenvalue \(6+2z\). Differentiating the eigenvector equation and
taking its inner product with the unit eigenvector gives derivative
\(2(1-z^2)/(L+1)\) with respect to \(h\) at zero. The simple roots
depend analytically on \(h\) near zero.

Equality of two nonzero directed differences and of their derivatives
would determine the same difference and the same difference of squares
of the two cosines, thus the same ordered pair. Equal sums and equal
derivatives of sums likewise determine the sum and sum of squares,
thus the same unordered pair. As the lists are finite, all collisions
are absent for sufficiently small positive \(h\) at this length.

For the list \((d_p)_p\) of \emph{all ordered} differences with
\(i\ne j\), form \(\prod_{p<q}(d_p-d_q)^2\). Do the same for the
unordered sum list. Each product
is a symmetric polynomial with integer coefficients in the roots.
Expressing it in elementary symmetric polynomials, namely the signed
coefficients of \(\det(zI-T)\), gives an integer polynomial in \(h\).
Neither polynomial vanishes identically by the preceding argument.

The chosen \(h\) is transcendental. Its truncation at \(m\) has
denominator dividing \(q=10^{m!}\) and error at most \(2q^{-(m+1)}\).
If a nonzero integer polynomial of degree \(d\) vanished at \(h\),
its values at the distinct truncations would eventually be nonzero
and of magnitude at least \(q^{-d}\). A bounded derivative on
\([0,1]\) would instead give \(O(q^{-(m+1)})\), a contradiction.
This proves both conditions for every length. The proof below also
allows any \(h=h_L\in[0,1]\) satisfying the two conditions.

\subsection{Boundary couplings and resolved jumps}

The three independent Hermitian couplings are
\[
 A_1=n_1,\qquad A_2=c_1^*c_2^*+c_2c_1,\qquad A_3=X_1 .
\]
Their physical support is contained in \(\{1,2\}\). For each coupling
we retain just the positive-frequency monomials listed below and their
adjoints. We write \(b\) for the coefficient of a monomial.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Coupling & Monomial & \(\lvert b\rvert\) \\
\midrule
\(A_1\) & \(f_{i+1}^*f_i\), \(i<L\)
 & \(\lvert v_{i+1}(1)v_i(1)\rvert\) \\
\(A_2\) & \(f_i^*f_{i+1}^*\), \(i<L\)
 & \(\lvert v_i(1)v_{i+1}(2)-v_{i+1}(1)v_i(2)\rvert\) \\
\(A_3\) & \(f_L^*\)
 & \(\lvert v_L(1)\rvert\) \\
\bottomrule
\end{tabular}
\end{center}
The coefficients follow by substituting \(c_j=\sum_i v_i(j)f_i\).
The frequency of a monomial
is the sum of the created energies minus the sum of the removed
energies, regardless of spectators. Section~\ref{sec:frequencies}
therefore isolates the indicated monomials even when many-body
energies are degenerate. The second coefficient is nonzero since
\(v_i(2)=(\epsilon_i-6-h)v_i(1)\).
The jumps are spatially extended. For example \(f_L^*\) has a nonzero
component at the far end since the eigenvector recursion also works
from the last site.

\subsection{Rates and the change of variables}

Each two-mode jump toggles a pair of consecutive occupations. In the
sequence of their cumulative parities, only one sign changes. This is
the spin that the heat bath will update.

Let \(w_i=1-2f_i^*f_i\) denote an occupation sign and also its value
on a basis string. Define
\[
 x_0=1,\qquad x_i=\prod_{j\le i}w_j,\qquad
 J_i=\epsilon_i/2,\qquad J_{L+1}=0 .
\]
Since \(w_i=x_{i-1}x_i\), this is a bijection. Up to a constant the
energy is \(-\sum_{i=1}^L J_i x_{i-1}x_i\). Toggling \(w_i,w_{i+1}\)
flips just \(x_i\), and toggling \(w_L\) flips just \(x_L\). Put
\begin{equation}\label{eq:clock}
 \alpha_i=\frac{1+\one_{\{i=1\}}}
                  {1-\tanh(\beta(J_i+J_{i+1}))}.
\end{equation}
For each frequency \(d\) retained above, including its reverse, take
\begin{equation}\label{eq:filter}
 g(d)=\frac{\alpha_i}{|b|^2(1+e^{\beta d})},
\end{equation}
with \(i=L\) for \(A_3\). Set the rates at all other frequencies of
that coupling to zero. These rates are finite and satisfy detailed
balance. To extend them to functions on the real line one can
interpolate \(e^{\beta d/2}g(d)\) with even pairs of nonnegative
smooth bumps on disjoint neighborhoods avoiding the remaining
frequencies, then multiply by \(e^{-\beta d/2}\).

The filters depend on \(L\). Small boundary overlaps may require large
values of \(g\), and nearby frequencies may require fine resolution.
There is no uniform bound on either requirement here. The theorem
makes no assertion for a fixed broadband bath or a strictly local
XX dissipator.

For each pattern on the affected occupations exactly one directed
monomial applies. The factor \(|b|^2\) cancels in~\eqref{eq:filter}.
Consequently the population flip rates are
\begin{equation}\label{eq:path}
 c_i(x)=\frac{\alpha_i}
 {1+\exp[2\beta x_i(J_i x_{i-1}+J_{i+1}x_{i+1})]},
\end{equation}
omitting the missing neighbor at \(L\). The energy increase is
\(\epsilon_iw_i+\epsilon_{i+1}w_{i+1}\) for \(i<L\), and \(\epsilon_Lw_L\)
at \(L\). This is a heat bath with clock \(\alpha_i\) and reversible
Gibbs law \(\pi\) in the \(x\)-coordinates with \(x_0=1\).
The individual occupation-transition rates stay bounded at fixed
\(\beta\), since the energies are bounded. The doubled first clock
will also give a strict decay estimate at the endpoint.

For this path write \(a_L=L^{-1}\sum_i e^{-2\beta J_i}\).
At \(h=0\) the sine eigenvalues give the integral of
Theorem~\ref{thm:xx} by Riemann sums. Adding \(h n_1\) increases the
ordered one-particle eigenvalues by nonnegative amounts summing to
\(h\), by the variational principle and the trace. The change in
\(a_L\) is \(O_\beta(L^{-1})\), so \(a_L\to a\).

\section{Orthogonal degrees and a uniform tail bound}\label{sec:degree}

Both heat baths preserve the degree filtration of spin polynomials.
This gives a decay estimate for each degree, but a point mass can have
a large projection onto that degree. We bound the two effects together,
also for the conditional chains needed to control coherences.

In the classical variables of~\eqref{eq:ring} or~\eqref{eq:path}, we
allow a set \(B\) of spins to be frozen at prescribed values. The
remaining sites update at their original rates, with the conditional
Gibbs law as stationary measure. Constants may depend on
the fixed model parameters and, when indicated, on \(R\) or a fixed
degree. They are independent of \(L\), the initial string and the
frozen values. We take \(L\) large enough that \(t_L-Rw_L\ge0\)
when using a bounded window.

\subsection{The one-spin equation}\label{sec:walk}

The evolution of a single spin determines the highest-degree terms in
the evolution of a product. For the column \(x\) of coordinate functions
the one-spin equation has the form
\[
 Gx=Nx+b,\qquad N=-\lambda I+Q .
\]
On the ring \(b=0\) and \(Q\) jumps in either direction at rate
\(\gamma/2\). On the path set
\[
 \begin{aligned}
 q_i^-&=\alpha_i\frac{\sinh(2\beta J_i)}
                  {\cosh(2\beta J_i)+\cosh(2\beta J_{i+1})},\\
 q_i^+&=\alpha_i\frac{\sinh(2\beta J_{i+1})}
                  {\cosh(2\beta J_i)+\cosh(2\beta J_{i+1})}.
 \end{aligned}
\]
Evaluating the conditional mean for equal and opposite neighbors gives
\[
 Gx_i=-\alpha_i x_i+q_i^-x_{i-1}+q_i^+x_{i+1},
 \qquad \alpha_i-q_i^--q_i^+=1+\one_{\{i=1\}} .
\]
The fixed left spin contributes \(b=q_1^- e_1\). The matrix \(Q\) describes the walk with left
and right rates \(q_i^-,q_i^+\) on existing edges, killed at site \(1\)
at rate \(q_1^-+1\). In particular \(q_L^+=0\). The reversible weights
\[
 \nu_i=\frac{\cosh(2\beta J_i)+\cosh(2\beta J_{i+1})}{\alpha_i}
\]
are bounded above and away from zero, as are the conductances
\(\nu_i q_i^+=\nu_{i+1}q_{i+1}^-\) on existing edges. On the ring take
\(\nu_i=1\). Freezing sites restricts \(N\) to the principal submatrix
on free sites and changes the constant term. Jumps into frozen sites
become killing in \(Q\).

In either geometry \(e^{tQ}\) is substochastic. The quadratic form of
\(-Q\) in \(\langle z,y\rangle_\nu=\sum_i\nu_i z_i y_i\) on real
vectors is the sum of edge conductances times squared differences,
plus weighted killing rates times squared values. Reversing the signs
of the two off-diagonal entries across the closing edge of a full ring
replaces one squared difference by a squared sum, preserving positivity
of this form. Denote the changed matrix by \(Q_-\) and put \(Q_+=Q\).
On a path or a cut ring order each free component as an interval and
use \(Q_-=Q_+=Q\).

\subsection{The exterior action and the closing sign}\label{sec:wedge}

Write \(X_S(x)=\prod_{i\in S}x_i\) for a scalar monomial on the free
sites and \(\cF_k\) for the span of those with \(|S|\le k\). Put
\(\cW_k=\cF_k\ominus\cF_{k-1}\) in the stationary inner product,
starting with \(\cF_{-1}=0\). Only one spin changes at a time, so
\[
 G X_S=\sum_{i\in S}(Gx_i) X_{S\setminus\{i\}}.
\]
It follows that \(\cF_k\) is invariant. Reversibility gives invariance
of \(\cW_k\) as well.

The resulting motion of the indices differs from independent walks
in two respects. A move to an occupied neighbor disappears modulo lower
degrees since \(x_j^2=1\). A move to an empty neighbor preserves order
except across the closing edge of a ring, where it crosses \(k-1\)
positions. Consequently, on the column of degree-\(k\) monomials modulo
\(\cF_{k-1}\) the generator is the additive exterior action of
\[
 N_k=-\lambda I+Q_{(-1)^{k-1}}\qquad(k\ge1),
\]
where the subscripts \(+1,-1\) indicate \(+,-\). This action applies
\(N_k\) in each of \(k\) slots in turn and sums the results.
The sign in \(N_k\) cancels the reordering sign on the closing edge.
Differentiating a wedge of \(k\) evolving vectors shows that the
exponential is \(\bigwedge^k e^{tN_k}\), whose entries are the
ordered minors of \(e^{tN_k}\).

By invariance of the lower degrees and their orthogonal complement,
projection onto \(\cW_k\) identifies the quotient action with the
restriction to this space. Wedging an eigenbasis shows that its eigenvalues
are sums of \(k\) distinctly indexed eigenvalues of \(N_k\), hence at
most \(-k\lambda\). By self-adjointness, \(P_t=e^{tG}\) satisfies
\begin{equation}\label{eq:degree}
 \big\|P_t\vert_{\cW_k}\big\|_{2\to2}\le e^{-k\lambda t}
\end{equation}
in stationary norm, also for the constant degree \(k=0\).

\subsection{A basis from the open Gibbs law}

To estimate point evaluation we need polynomials that are orthogonal
and individually bounded at fixed degree. Cutting the ring at one bond
allows us to construct them by conditioning from left to right.

On the full path let \(\pi_0=\pi\) and \(u_i=\tanh(\beta J_i)\).
On the full ring remove the closing bond to obtain \(\pi_0\) and take
\(u_1=0\), \(u_i=u=\tanh(\beta J)\) for \(i>1\). In both cases, using
\(x_0=1\) in the next display, define
\begin{equation}\label{eq:basis}
 B_i(x)=\frac{x_i-u_i x_{i-1}}{\sqrt{1-u_i^2}},
 \qquad B_S(x)=\prod_{i\in S}B_i(x).
\end{equation}
Under the open law, the conditional mean of \(x_i\) given its past is
\(u_i x_{i-1}\), as is seen by normalizing the two possible bond
weights. Thus \(B_i\) has conditional mean zero and conditional second
moment one. In the inner product of two basis products, conditioning
removes a common largest index and gives zero at the first unmatched
index. This proves orthonormality of the \(B_S\) without any independence
assumption on the \(B_i\).
By dimension the products with \(|S|\le k\) span \(\cF_k\).
On the full ring \(\E_{\pi_0}x_1x_L=u^{L-1}\), so
\begin{equation}\label{eq:seam}
 r=\frac{d\pi}{d\pi_0}=\frac{1+u x_1x_L}{1+u^L}.
\end{equation}
Both \(r\) and its reciprocal are uniformly bounded.

With frozen spins we use the product of the open laws on the remaining
intervals, omitting fixed-end fields and starting each interval with a
fair spin. At most
\(2|B|+1\) boundary bonds or fields are removed. Bounding each omitted
Boltzmann factor and the normalization shows that the density ratio in
either direction is at most \(C^{1+|B|}\). This covers the case of no
free sites too. Formula~\eqref{eq:basis} on each interval, starting with
\(u_i=0\) at its first site, again gives an orthonormal basis. Always
\(|B_i|\le M\) for a fixed \(M\ge1\).

\subsection{Point masses and high degrees}\label{sec:tail}

Let \(\pi_B\) be the stationary law with the designated variables fixed,
let \(n\le L\) count the free sites and put \(K_t^x(y)=P_t(x,y)/\pi_B(y)\).
Reversibility gives \(K_t^x=P_tK_0^x\). For \(0\le k\le n\) the squared
norm of point evaluation on \(\cF_k\) is bounded by
\[
 C^{1+|B|}\sum_{j=0}^k\binom nj M^{2j}
 \ \le\ C^{1+|B|}\frac{(2M^2L)^k}{k!}.
\]
Under the reference law the squared norm of evaluation is the sum of
the squared basis values. Bounding each factor and comparing the two
norms gives the first inequality. The second follows
because \((M^2L)^j/j!\) increases up to \(k\) and \(k+1\le2^k\).
The projection of \(K_0^x\) represents point evaluation, so the same
bound applies to the squared norm of its degree component. With
\(\Pi_{\cW_k}\) denoting stationary orthogonal
projection, \eqref{eq:degree} and \(e^{-2\lambda t}=e^{-2s}/L\) give
for \(|s|\le R\)
\begin{equation}\label{eq:tail}
 \sum_{k\ge m}\|\Pi_{\cW_k} K_t^x\|_{2,\pi_B}^2
 \le C^{1+|B|}\sum_{k\ge m}\frac{(2M^2 e^{2R})^k}{k!}.
\end{equation}
For \(B=\varnothing\) the tail vanishes uniformly as \(m\to\infty\).
For arbitrary \(B\) and \(m=0\) the whole squared norm is bounded by
\(C_R C^{|B|}\) at the time scale of the original chain.

\section{Recovering the likelihood ratio}\label{sec:likelihood}

The tail estimate reduces the problem to identifying the contribution
of each fixed degree. Most sets of a fixed size have their sites so far
apart that the corresponding walks hardly interact on the mixing time
scale. This separation turns the minors of the one-spin evolution into
products, with an error we can sum in mean square.

There are no frozen spins in this section. For the column \(B(x)\)
of~\eqref{eq:basis} write \(B(x)=U(x-\mu)\), where
\(\mu=\E_{\pi_0}x\). The matrix \(U\) is lower bidiagonal with diagonal
\((1-u_i^2)^{-1/2}\) and subdiagonal \(-u_i(1-u_i^2)^{-1/2}\).
On the ring \(\mu=0\), and on the path \(\mu_i=\prod_{j\le i}u_j\).
Both \(U\) and \(U^{-1}\) have uniformly bounded absolute row and
column sums. Indeed back substitution gives
\((U^{-1})_{ij}=\sqrt{1-u_j^2}\prod_{\ell=j+1}^i u_\ell\) for
\(j\le i\), which decays geometrically in \(i-j\).

For each initial string \(x\) define
\begin{equation}\label{eq:ansatz}
 \begin{aligned}
 h_i&=e^{-\lambda t}\,[U e^{tQ}(x-\mu)]_i,\\
 f^{(k)}(y)&=\sum_{|S|=k}\Big(\prod_{i\in S}h_i\Big)B_S(y),
 & f(y)&=\sum_{k=0}^L f^{(k)}(y)=\prod_{i=1}^L(1+h_i B_i(y)).
 \end{aligned}
\end{equation}
The \(h_i\) are likelihood coefficients, distinct from the end field
\(h\). Substochasticity gives \(\max_i |h_i|\le C_R/\sqrt L\).
Our aim is the uniform approximation
\begin{equation}\label{eq:approx}
 \sup_{x,\ |s|\le R}\|K_t^x-f\|_{2,\pi}=o(1).
\end{equation}
Total variation depends on the absolute first moment about \(1\),
which a bound on the second moment alone would not determine.

\subsection{Fixed-degree tests}

The open-law basis need not be orthogonal on the ring. Projecting out
the lower degrees gives test functions for the ring without changing
their leading monomials.

Fix \(k\ge1\). Let \(\Psi_S=(I-\Pi_{\cF_{k-1}}^\pi) B_S\)
for \(|S|=k\), with projection in \(L^2(\pi)\), and write \(\Psi\)
for their column. For every coefficient vector \(v\),
\begin{equation}\label{eq:tests}
 c\|v\|_2\le \Big\|\sum_S v_S\Psi_S\Big\|_{2,\pi}\le C\|v\|_2 .
\end{equation}
The middle norm is the distance from \(\sum_S v_S B_S\) to lower
degrees. Comparing the measures and using open orthonormality proves
both bounds. Thus the \(\Psi_S\) form a basis of \(\cW_k\).

Modulo lower degrees the change from the column of \(X_S\) to that of
\(B_S\) is \(\bigwedge^k U\). In the expansion each factor picks its
own index or its predecessor, so distinct chosen indices occur in
increasing order. Repetitions and the constant at the first site lower
the degree. Thus no permutation sign is lost. Section~\ref{sec:wedge}
now gives
\begin{equation}\label{eq:minor}
 \begin{aligned}
 \big(\langle K_t^x,\Psi_S\rangle_\pi\big)_S
  &=(P_t\Psi)(x)
   = e^{-k\lambda t}\big(\textstyle\bigwedge^k M_k(t)\big)\Psi(x),\\
 M_k(t)&=U e^{tQ_{(-1)^{k-1}}}U^{-1}.
 \end{aligned}
\end{equation}
All classical functions here are real. The Euclidean operator norm of
\(M_k(t)\) is uniformly bounded by weighted contraction of the walk,
comparability of the weights and the bounds on \(U^{\pm1}\). The same
holds for the wedge at fixed \(k\), by restriction of the tensor power
to alternating tensors.

In~\eqref{eq:minor} replacing \(\Psi(x)\) by \((B_S(x))_S\) costs
\(O_{k,R}(L^{-1/2})\) in Euclidean norm on the right. To see why the
number of tests incurs no further loss, consider any unit coefficient
vector. The lower-degree projection of the corresponding combination
of \(B_S\) has bounded stationary norm. Section~\ref{sec:tail} bounds
its point evaluation by \(C_kL^{(k-1)/2}\). The supremum over these
vectors gives the Euclidean norm of the discarded column before the
wedge acts. The claimed error follows from the wedge bound and
\(e^{-k\lambda t}=e^{-ks}L^{-k/2}\).

We localize each row on a scale longer than the typical number of
steps of the walk. Put \(m=\lceil(\log L)^2\rceil\). The absolute row sums of \(M_k(t)\)
are bounded, including for the signed walk. For a row \(i\) farther
than \(2m\) from both ends of the linear order, the row differs by
\(o(1)\) in \(\ell^1\) from the corresponding row of \(Ue^{tQ}U^{-1}\)
truncated to \([i-m,i+m]\), uniformly. Indeed, for a fixed \(d\)
dominating all exit rates including killing, the Poisson expansion is
\[
 e^{tQ_\pm}=e^{-dt}\sum_{j\ge0}\frac{(dt)^j}{j!}(I+Q_\pm/d)^j .
\]
The absolute entries of the signed powers are bounded by the unsigned
ones. For at most \(m/3\) steps from \(i\) or \(i-1\), no path reaches
the closing edge, and each stays within \(m/3+1\) sites of \(i\).
The remaining Poisson tail is \(o(1)\) since \(t=O_R(\log L)\).
The additional tail from \(U^{-1}\) is geometric.

Suppose all rows in \(S\) satisfy this condition and have mutual
distances greater than \(2m\). Their truncated supports are disjoint
and ordered. In a minor with one column per support only the ordered
matching survives, and all other minors vanish. The minor expansion
against \((B_T(x))_T\) therefore equals the product of the truncated
row evaluations on \(B(x)\). Without truncation the unsigned row
evaluations are precisely \(e^{\lambda t}h_i\).
Expanding determinants bounds the sum of absolute minors by the
product of the absolute row sums. Multilinearity and \(|B_T|\le M^k\)
thus give error \(o(1)\) per such set before multiplication by
\(e^{-k\lambda t}\). There are \(O_k(mL^{k-1})\) exceptional sets,
each costing \(O_k(1)\) before that factor. Squaring and summing,
their contribution is \(O_{k,R}(m/L)\), and we obtain
\begin{equation}\label{eq:fixed}
 \left\|\left(\langle K_t^x,\Psi_S\rangle_\pi
       -\prod_{i\in S}h_i\right)_{|S|=k}\right\|_2=o(1).
\end{equation}

\subsection{Restoring the closing bond}

On the path the tests are orthonormal. On the ring a bounded comparison
of norms would lose the profile constant. What matters is how the
closing bond changes the inner product with the particular function
constructed above. We will show that
\begin{equation}\label{eq:close}
 \sup_{g\in\cF_k,\ \|g\|_{2,\pi}\le1}
 \big|\langle f^{(k)},g\rangle_\pi
       -\langle f^{(k)},g\rangle_{\pi_0}\big|=o(1).
\end{equation}
The terms of \(f^{(k)}\) indexed by sets meeting
\(\{1\}\cup\{L-m+1,\ldots,L\}\) have combined open squared norm
\(O_{k,R}(m/L)\) by~\eqref{eq:ansatz}. For the remaining terms the
endpoint spins admit the expansions
\[
 x_1=B_1,\qquad
 x_L=u^m x_{L-m}+\sqrt{1-u^2}\sum_{j=L-m+1}^L u^{L-j}B_j .
\]
Multiplying each remaining product by \(B_1B_j\) in this sum gives
an open basis product of degree \(k+2\), orthogonal to \(\cF_k\).
The residual multiplier is bounded by \(u^m\).
Equation~\eqref{eq:seam}, the bounded norms of \(f^{(k)}\) and
\(u^L\to0\) prove~\eqref{eq:close}. On the path the error is zero.

Under the open law,
\(\langle f^{(k)},\Psi_S\rangle_{\pi_0}=\prod_{i\in S}h_i\)
since \(\Psi_S-B_S\) has lower degree. Testing on unit vectors in
\(\cW_k\) and using~\eqref{eq:tests}, \eqref{eq:fixed}
and~\eqref{eq:close} gives
\(\|\Pi_{\cW_k}(K_t^x-f^{(k)})\|_{2,\pi}=o(1)\).
Testing~\eqref{eq:close} on lower degrees bounds the remaining
projection of \(f^{(k)}\) by \(o(1)\). Hence
\[
 \|\Pi_{\cW_k}K_t^x-f^{(k)}\|_{2,\pi}=o(1)
\]
for each fixed \(k\), including the immediate case \(k=0\).
Finally open orthonormality yields
\[
 \Big\|\sum_{k\ge m'} f^{(k)}\Big\|_{2,\pi}^2
 \le C\sum_{k\ge m'}\frac{(\sum_i h_i^2)^k}{k!}.
\]
The sum of squares in the numerator is bounded uniformly. Thus we may
first let the length tend to infinity at a fixed degree cutoff and
then send the cutoff to infinity. The last bound and~\eqref{eq:tail}
control the two tails, proving~\eqref{eq:approx}.

\section{The Gaussian limit and the worst initial string}\label{sec:optimize}

The logarithm of the product approximation is a sum of small terms.
Its limiting variance can depend on the starting string. We first
compute the distance along sequences for which the variance converges,
then optimize the variance before passing to the worst case.

\subsection{Evaluating total variation}

Put \(V=\sum_i h_i^2\). Along any sequence of lengths tending to
infinity, starting strings and bounded offsets with \(V\to v\), we
claim that under \(\pi_0\)
\begin{equation}\label{eq:gauss}
 \log f=\sum_i h_i B_i-\tfrac12 V+o_{\mathbb P}(1)
       \ \Longrightarrow\ \mathcal N(-v/2,v).
\end{equation}
For large \(L\) the factors of \(f\) are positive. The cubic Taylor
remainder is bounded by \(C\sum_i|h_i|^3=o(1)\). The fluctuation
\(\sum_i h_i^2(B_i^2-1)\) has variance at most
\(C\sum_i h_i^4=o(1)\) since the centered squares have conditional
mean zero given their past.

For each real \(z\), conditional Taylor expansion gives
\[
 \left|\E_{\pi_0}\!\left[e^{\ii z h_i B_i}\mid x_1,\ldots,x_{i-1}\right]
             -e^{-z^2h_i^2/2}\right|\le C_z |h_i|^3.
\]
Iterating from the last site gives convergence of characteristic
functions of \(\sum_i h_i B_i\) to \(e^{-z^2v/2}\). To see the
distributional conclusion directly, add an independent centered
Gaussian of variance \(\eta^2>0\). The resulting density at \(y\)
is the integral of the characteristic function against
\(e^{-\ii zy-\eta^2 z^2/2}\,dz/(2\pi)\), by the Gaussian integral.
Dominated convergence gives convergence on bounded intervals to the
Gaussian law of variance \(v+\eta^2\). The bounded second moments
control both tails. Removing the added variable changes expectations
of \(1\)-Lipschitz functions by at most \(\eta\). Letting
\(\eta\downarrow0\) and approximating interval indicators at continuity
points by piecewise linear functions proves~\eqref{eq:gauss}, including
the degenerate case \(v=0\).

On the ring, omitting the last \(m=\lceil(\log L)^2\rceil\) terms of
\(\log f\) costs \(O_R(m/\sqrt L)\) deterministically. By~\eqref{eq:seam},
\[
 \E_{\pi_0}[r\mid x_1,\ldots,x_{L-m}]
   =\frac{1+u^{m+1}x_1 x_{L-m}}{1+u^L}\longrightarrow1
\]
uniformly. The truncated statistic therefore has the same limit
under either law, and~\eqref{eq:gauss} holds under \(\pi\) too.

Equation~\eqref{eq:approx} allows replacement of \(K_t^x\) by \(f\)
in \(L^1(\pi)\). The uniform second-moment bound on \(f\) gives
uniform integrability. For \(Z\) standard normal we obtain
\begin{equation}\label{eq:tv}
 \tfrac12\|P_t(x,\cdot)-\pi\|_1
 \longrightarrow\tfrac12\E\big|e^{\sqrt v Z-v/2}-1\big|
 =2\Phi(\sqrt v/2)-1 .
\end{equation}
For \(v>0\) the exponential exceeds one precisely when \(Z>\sqrt v/2\).
Completing the square turns its integral over this half-line into the
Gaussian mass to the left of the threshold. Subtracting the original
right-tail mass gives the last equality. At \(v=0\) both sides vanish.
Using only the
second moment of the limiting likelihood ratio would give the upper
bound \(\tfrac12\sqrt{e^v-1}\), which loses the profile. Since \(V\) is
bounded, a sequence of strings and offsets on which the error stayed
away from zero would have a subsequence with convergent variance,
contradicting~\eqref{eq:tv}. Thus the error in replacing the distance by
\(2\Phi(\sqrt V/2)-1\) tends to zero uniformly over all strings
and \(|s|\le R\).

\subsection{Maximizing the variance}

The difference between neighboring spins enters the variance through
the bidiagonal change of basis. The walk smooths these differences
before the change of basis is applied.

Write \(z=e^{tQ}x\), so \(|z_i|\le1\). We have \(\|\mu\|_2=O(1)\)
by geometric decay. The Euclidean operator bounds show that replacing
\(x-\mu\) by \(x\) in the formula for \(V\) changes it by
\(O_R(L^{-1/2})\). By the form in Section~\ref{sec:walk} and the
weighted spectral theorem,
\[
 \sum_{i=2}^L(z_i-z_{i-1})^2
 \le C\langle z,-Qz\rangle_\nu\le C' L/t .
\]
Here \(\sup_{r\ge0} r e^{-2tr}=1/(2et)\). In \(Uz\), replacing each
predecessor by the current value thus costs \(O(\sqrt{L/t})\) in
Euclidean norm. Both vectors have norm \(O(\sqrt L)\), and the first
row contributes \(O(1)\) to the squared norm. With
\((1-u_i)^2/(1-u_i^2)=e^{-2\beta J_i}\) on the uncut bonds, we get
\begin{equation}\label{eq:variance}
 V=\frac{e^{-2s}}{L}\sum_{i=1}^L e^{-2\beta J_i} z_i^2+o(1)
     \le a_L e^{-2s}+o(1),
\end{equation}
where on the ring \(J_i=J\), \(a_L=e^{-2\beta J}\), and the cut first
row is absorbed in the error.

For \(x=\one\) the ring gives \(z=\one\). On the path,
\[
 \one-z=\int_0^t e^{rQ}(-Q\one)\,dr .
\]
The vector \(-Q\one\) is bounded, nonnegative and supported at site
\(1\). Reversibility with comparable weights bounds the column sums
of \(e^{rQ}\). Hence \(\sum_i(1-z_i^2)\le2\sum_i(1-z_i)=O(t)=o(L)\).
The all-plus string therefore attains the upper bound
in~\eqref{eq:variance} up to \(o(1)\) in both models. On the path
this string is the occupation vacuum, also the physical all-zero
spin state. Monotonicity in \(V\), \eqref{eq:tv}, \eqref{eq:variance}
and \(a_L\to a\) prove the asserted profile for the worst population
input.

\subsection{A measurement attaining the limit}

For the all-plus start an asymptotically optimal event is
\(\sum_i h_i B_i(y)>V/2\). Indeed~\eqref{eq:approx} bounds the change
in advantage on replacing the true likelihood ratio by \(f\).
The event \(\{f>1\}\) maximizes the integral of \(f-1\), and the
expansion in~\eqref{eq:gauss} moves its threshold by a term vanishing
in probability. The limiting variance is positive on compact windows,
so disagreement has vanishing equilibrium probability. Its evolved
probability also vanishes by Cauchy--Schwarz and~\eqref{eq:tail}.

On the ring this test reduces to total magnetization. Directly
from~\eqref{eq:ansatz},
\[
 \begin{aligned}
 \sum_i h_i B_i(y)
  &=e^{-\lambda t}\left[a\sum_i y_i+\frac{u}{1+u}(y_1+y_L)\right],\\
 V&=e^{-2\lambda t}[1+(L-1)a].
 \end{aligned}
\]
The endpoint correction is \(o(1)\), and \(V=a e^{-2s}+o(1)\).
The same continuity argument gives the limiting advantage for the
event \(\sum_i y_i>\sqrt L\,e^{-s}/2\).

\section{Uniform elimination of coherences}\label{sec:coherence}

Decay of individual matrix entries would leave exponentially many
terms to sum. We group entries by the positions where their two
strings disagree. This grouping is preserved by every common jump and
allows us to sum squared norms rather than trace norms.

We work in the physical spin basis on the ring and the occupation basis
on the path, labeling either basis by the classical strings \(x\). For a
subset \(D\) of the \(L\) positions, let \(\tau_D x\) toggle exactly
those physical spins on the ring or exactly those \emph{occupation
signs} on the path, converting back to \(x\) afterward. In either
case \(\tau_D\) multiplies the coordinates of \(x\) by a fixed sign
pattern. Define
\[
 r_D(x,t)=\bra{x}e^{t\cL}(\rho)\ket{\tau_D x}.
\]
Every retained jump acts as a partial permutation with amplitudes and
has diagonal squared modulus. Common jumps flip the same coordinates
on the two strings. Thus each mismatch set \(D\) evolves separately,
including the population sector \(D=\varnothing\). Positivity of
\(\rho\) and Cauchy--Schwarz give
\begin{equation}\label{eq:mass}
 \sum_x |r_D(x,0)|
 \le\sum_x\sqrt{\rho_{xx}\rho_{\tau_Dx,\tau_Dx}}\le1 .
\end{equation}
If \(A\) is the entire off-diagonal part at time \(t\), then
\begin{equation}\label{eq:weighted}
 \|A\|_1^2
 \le\|\sigma^{1/2}\|_2^2\,\|\sigma^{-1/2}A\|_2^2
 =\sum_{D\ne\varnothing}\sum_x\frac{|r_D(x,t)|^2}{\pi(x)} .
\end{equation}
The inequality follows by applying Hilbert--Schmidt Cauchy--Schwarz
to \(\Tr(U\sigma^{1/2}\sigma^{-1/2}A)\) and maximizing over unitaries
\(U\). This one-sided weight allows conditioning on the first string
of each pair.

\subsection{Conditioning on the blocked sites}

We compare one column at a time, since even within a single sector
the blocked sites can depend on the initial spins. For an initial
matrix unit in sector \(D\), suppose a set \(B\) of
\(x\)-sites cannot update in common and stays fixed along all allowed
moves. At other sites assume that the recycling entry has modulus
at most the first-string rate and that the loss equals that rate.
At blocked sites there is only loss, at total rate at least
\(\kappa_D\) throughout this evolution. Then the column starting at
\(x\) in the sector semigroup is bounded in absolute value entrywise by
\begin{equation}\label{eq:comparison}
 e^{-\kappa_D t}P_t^B(x,\cdot),
\end{equation}
where \(P^B\) is the heat bath with \(B\) frozen at \(x_B\).
To justify the comparison despite possible signs, we shift the forward
sector generator on this slice and the frozen forward generator with
loss \(\kappa_D\) by the same scalar multiple of the identity. For a
large enough shift both diagonals are nonnegative. The second matrix
then dominates the absolute entries of the first. This domination
persists under powers and hence under exponentiation. Removing the
common scalar factor proves~\eqref{eq:comparison}.

Passing back from the conditional law costs the reciprocal of the
probability of the frozen configuration. Bounded nearest-neighbor
interactions give a positive uniform lower
bound \(c\) on every single-site conditional spin probability.
Averaging over unspecified spins preserves this bound. Successive
conditioning gives \(p_B=\pi\{y:y_B=x_B\}\ge c^{|B|}\).
By~\eqref{eq:tail} with \(m=0\),
\[
 \sum_{y:y_B=x_B}\frac{P_t^B(x,y)^2}{\pi(y)}
 =p_B^{-1}\left\|\frac{P_t^B(x,\cdot)}{\pi_B}\right\|_{2,\pi_B}^2
 \le c^{-|B|} C_R C^{|B|}.
\]
If \(|B|\le C_0|D|\), the triangle inequality in the weighted Euclidean
norm combines these column bounds. By~\eqref{eq:mass} the absolute
values of the initial coefficients sum to at most one. Enlarging \(C\)
and squaring gives
\begin{equation}\label{eq:sector}
 \sum_x\frac{|r_D(x,t)|^2}{\pi(x)}
 \le C_R C^{|D|} e^{-2\kappa_D t}.
\end{equation}
Thus the size and loss bounds must be uniform over columns, but the
blocked set itself need not be the same for each column.

\subsection{Loss and counting on the ring}\label{sec:ring-loss}

The loss on the ring comes from two sources: cancellation of the two
Pauli amplitudes and a mismatch of the energy costs. Write \(d=|D|>0\).
A common jump at \(i\) requires equal energy
increases. When these agree, the \(X_i,Y_i\) recycling amplitudes
sum to the flip rate times
\((1+x_i(\tau_Dx)_i)/2\). Every site of \(D\) is therefore blocked.
Outside \(D\) the increases agree exactly when the sum of neighboring
spins in \(D\) is zero. A site with one neighbor in \(D\) is blocked.
With two neighbors in \(D\) it is blocked if those spins agree.
This rule depends only on the frozen spins of \(D\), so \(B\) stays
fixed and \(|B|\le3d\). At allowed sites the two rates agree.
At a blocked site the loss is the average of the two rates
in~\eqref{eq:ring}.

Widely separated disagreements give more choices for their locations,
but they also block more neighbors. Let \(b\) count cyclic gaps with at least two consecutive sites of
\(D^c\) between successive members of \(D\). There are \(2b\) outside
sites with exactly one neighbor in \(D\). If \(m_i\) counts the edges
incident with \(i\) crossing between \(D\) and \(D^c\), the average
flip rate there is at least \(\lambda/2+\gamma m_i/4\), since
crossing-edge products cancel in the average. The \(d\) sites
in \(D\) and the \(2b\) specified outside sites account for at least
\(2b\) crossing incidences on each side. Thus we may take
\begin{equation}\label{eq:ring-loss}
 \kappa_D=d\lambda/2+b(\lambda+\gamma)=d\lambda/2+b .
\end{equation}

For \(b\ge1\) there are at most \(L^b4^d\) such sets at fixed \(d,b\).
Indeed a set is determined by the first member after each long gap,
the composition of \(d\) into groups ordered by starting position,
and the spacings \(1\) or \(2\) within each group. For \(b=0\) one has
\(d\ge L/2\), so \(2^L\le4^d\)
suffices. As \(b\le d\), summing~\eqref{eq:sector} at fixed \(d,b\)
gives at most
\[
 C_R(C_R')^d L^{-d/2} L^{b(1-1/\lambda)}.
\]
Here \(0<\lambda<1\), and all bounded window factors have been absorbed
into the constants. Summing over \(0\le b\le d\) and \(1\le d\le L\)
is bounded by \(C_R\sum_{d\ge1}(d+1)(C_R'/\sqrt L)^d=o(1)\).

\subsection{Loss and counting on the XX chain}

On the path a disagreement concerns an occupation, whereas the blocked
update concerns a cumulative parity. We therefore count the updates
that touch a mismatched occupation.

Let \(I_i=\{i,i+1\}\) for \(i<L\), \(I_L=\{L\}\). Each of the four
two-sign patterns has its own directed monomial for that update, and
the final single-sign update has two directions. Thus
\[
 B=\{i:I_i\cap D\ne\varnothing\}
\]
is exactly the blocked set of \emph{dual} spins. At unblocked sites
the common rates agree, with possible fermionic signs of modulus one.
At blocked sites the two input patterns differ.

By~\eqref{eq:clock}--\eqref{eq:path} the minimum rate at \(i\) is
\((1+\one_{\{i=1\}})/2\), attained only when all signs in \(I_i\)
are positive. After division by \(1+\one_{\{i=1\}}\), every other
rate exceeds \(1/2\) by a fixed positive amount. Indeed the maximum
energy cost occurs uniquely at the all-positive pattern, the energies
are in the compact interval \([4,9]\), and \(\beta>0\) is fixed.
At least one of the two strings has a nonminimal rate at each blocked
site. For some fixed \(\delta>0\) the average losses therefore allow
\begin{equation}\label{eq:path-loss}
 \kappa_D=(1/2+\delta)(|B|+\one_{\{1\in B\}}).
\end{equation}

Let \(d=|D|\), let \(b\) count runs of consecutive members of \(D\)
and put \(r=b-\one_{\{1\in D\}}\). Each run adds its predecessor to
\(B\) if it has one, so \(|B|=d+r\le2d\). At fixed \(d,b\) and
first-site status there are at most \(2^d L^r\) choices by specifying
run lengths and free starts. Since \(\lambda=1\), the total bound
at these parameters is at most
\[
 C_R(C_R')^d L^{r-(1/2+\delta)(d+r)}
 \le C_R(C_R')^d L^{-\eta d},\qquad
 \eta=\min(2\delta,1/2)>0.
\]
The exponent is linear on \(0\le r\le d\). One endpoint corresponds
to a single run starting at the boundary, the other to isolated
disagreements away from the first site. The estimate covers both.
There are at most \(2d\) choices of run count and first-site status
per \(d\), so the sum is \(o(1)\).

\begin{proof}[Conclusion of the proofs of Theorems~\ref{thm:ring}
and~\ref{thm:xx}]
Equations~\eqref{eq:weighted}--\eqref{eq:path-loss} give
\(\sup_{\rho,\ |s|\le R}\|A\|_1=o(1)\) in both models. The diagonal
evolves independently of these coherences. Since the input diagonal is
a mixture of point masses, convexity bounds its evolved distance by the
largest point-mass distance. Conversely, every point mass is the
diagonal of a basis state, which develops no coherences. Hence
\[
 0\le d_L(t)-\max_x\tfrac12\|P_t(x,\cdot)-\pi\|_1
 \le\tfrac12\sup_\rho\|A\|_1=o(1).
\]
Section~\ref{sec:optimize} gives the limit and the common attaining
input \(\ket{0}^{\otimes L}\).
\end{proof}

\section{Nonfactorizability}\label{sec:product}

The XX Hamiltonian is a sum of independent mode energies. Even so, no
choice of modes, or indeed of tensor factors, makes its channel a
product. To rule out a factorization at a single positive time, we
recover a constraint on the jump operators from the channel itself.

\subsection{A product test for the jumps}

Both semigroups converge to their unique full-rank Gibbs state at
each fixed length. Indeed every population flip rate is positive, so
the reversible population chain has only constants in the kernel
of its Dirichlet form. All other sectors decay in column-sum norm
by~\eqref{eq:comparison}, \eqref{eq:ring-loss} and~\eqref{eq:path-loss}.
This convergence persists upon adding the Hamiltonian term. In
particular every positive-time channel has the same unique invariant
state, by considering its powers.

In putative coordinates \(\mathcal H_A\otimes\mathcal H_B\), write
\[
 \mathcal M_A=\mathcal B(\mathcal H_A)\otimes I_B,\qquad
 \mathcal M_B=I_A\otimes\mathcal B(\mathcal H_B),\qquad
 \mathcal S=\mathcal M_A+\mathcal M_B .
\]
Here \(\mathcal B\) denotes the full matrix algebra. An operator on
one side means a member of \(\mathcal M_A\) or \(\mathcal M_B\).
The two sides commute, so \([\mathcal S,\mathcal M_A]\subseteq\mathcal M_A\).

\begin{lemma}
If a positive-time channel of either sampler, with or without the
Hamiltonian term, is a product on these two factors, then the span of
the retained jumps lies in \(\mathcal S\). Every square-zero member
of that span acts on one side.
\end{lemma}

\begin{proof}
We first remove the Hamiltonian part. If the channel is a product,
trace preservation makes the marginals of \(\sigma\) invariant for
the respective factors. Their product is then invariant, so uniqueness
implies \(\sigma=\sigma_A\otimes\sigma_B\). Taking the logarithm of this
faithful state and using \(\beta>0\) gives \(H\in\mathcal S\).
Hamiltonian conjugation therefore splits, and composing with its
inverse preserves the product structure.

It remains to pass from a product \(e^{t\cL}=E_A\otimes E_B\) at a
single \(t>0\) to a sum of generators. By detailed balance
the observable generator \(\cL^*\) is diagonalizable with real
eigenvalues. Its exponential has positive eigenvalues. The restrictions
of the latter to \(\mathcal M_A,\mathcal M_B\) identify with the unital
dual maps \(E_A^*,E_B^*\), so both are diagonalizable with positive
eigenvalues. In their tensor eigenbasis the real logarithm of each
product eigenvalue is the sum of the two logarithms. Since
\(\log(e^{t\cL^*})=t\cL^*\), taking adjoints yields
\[
 \cL=K_A\otimes\id_B+\id_A\otimes K_B
\]
for linear maps \(K_A,K_B\).

We can now read off the jump span without choosing a representation
of either factor as a dissipator. For a linear map \(T\) on matrices
define \(\mathcal J(T)\) by the linear rule
\[
 T(X)=MXN^*\quad\longmapsto\quad
 \mathcal J(T)(Y)=M\Tr(N^*Y).
\]
Matrix units for \(M,N\) give a basis of maps, so the rule is well
defined. Let \(P\) be Hilbert--Schmidt projection onto traceless
matrices. In \(P\mathcal J(\cL)P\) the anticommutator terms disappear
because one slot is \(I\). All retained jumps \(V_j\), with square
roots of positive rates included, are traceless in our models.
Consequently
\[
 P\mathcal J(\cL)P(Y)=\sum_j V_j\Tr(V_j^*Y).
\]
Its kernel is the orthogonal complement of their span, so its range
is precisely their span. In the split expression for \(\cL\) the
left and right multipliers in each term can be chosen on one side.
Since \(P\) preserves \(\mathcal S\), the range is contained in
\(\mathcal S\).

If \(W=A\otimes I+I\otimes B\) satisfies \(W^2=0\), only the cross term
in its square survives projection onto the tensor product of the two
traceless subspaces. Thus \(2A_0\otimes B_0=0\), where the subscript denotes
traceless part. One of \(A,B\) is scalar, so \(W\) acts on one side.
\end{proof}

\subsection{Application to the two samplers and a spectral check}

\begin{theorem}[Nonfactorizability]\label{thm:product}
For every \(L\ge3\) on the ring and \(L\ge2\) on the XX chain, no
channel at \(t>0\) in either theorem is unitarily conjugate to a tensor
product of channels on two or more factors of dimension greater than
one. This includes every single-site product in every Hilbert-space
decomposition, with or without the Hamiltonian term.
\end{theorem}

\begin{proof}
Suppose such a product exists. Grouping the factors into two nontrivial
sides gives a splitting to which the lemma applies. In each model we
will show that one side must contain the full matrix algebra.

On the ring, both \(R_i=(X_i+\ii Y_i)/2\) and its frequency component
\(R_i[4J]\) belong to the jump span, since we retain both Pauli couplings
at every flip frequency. Both operators square to zero, so each acts on
one side. With \(P_i^-=(I-Z_i)/2\), the identity
\(R_i[4J]=P_{i-1}^- R_i P_{i+1}^-\) shows that this component commutes
with neither \(Z_i\) nor \(X_{i+1}\). Operators on opposite sides commute.
Since \(Z_i=[R_i,R_i^*]\) and \(X_i=R_i+R_i^*\), the component forces
the operators at neighboring sites onto the same side. Going around
the ring puts every \(R_i\) there. Together with their adjoints they
generate the full spin matrix algebra.

On the XX chain, the square-zero jump \(f_L^*\) lies on one side, say
\(A\). Commutation with \(f_i^*f_{i+1}\in\mathcal S\) preserves that
side. Starting at the last mode, the identity
\([f_i^*f_{i+1},f_{i+1}^*]=f_i^*\) therefore puts every creator on
\(A\). The creators and their adjoints generate the vacuum projector
\(\prod_i(f_i f_i^*)\) and hence every matrix unit between occupation
vectors. In either case the opposite side could contain only scalars,
contrary to the assumed splitting.
\end{proof}

At large \(L\) the slowest nonconstant observable gives a second
obstruction. On the ring,
\eqref{eq:ring-loss} is strictly above \(\lambda\) for \(b\ge1\),
and also for \(b=0\) when \(L>4\). Degrees at least two have decay
at least \(2\lambda\) by~\eqref{eq:degree}. The connected one-spin
walk has only constants at eigenvalue zero, so the unique slow
observable up to scale is \(\sum_i x_i\), at rate \(\lambda\).

On the path \(|B|+\one_{\{1\in B\}}\ge2\) for every nonempty \(D\).
Thus~\eqref{eq:path-loss} gives at least \(1+2\delta\), and degrees
at least two decay at rate at least \(2\). Testing the form of \(-Q\)
on \(z_i=i\) gives a numerator \(O(L)\) and denominator of order
\(L^3\), so its lowest eigenvalue is \(O(L^{-2})\). Taking absolute
values of a minimizing vector cannot increase the form. A zero
coordinate of a nonnegative minimizer forces its neighbors to vanish
by the eigenvector equation, which is impossible. The tridiagonal
recursion determines the vector from its first coordinate, proving
simplicity. Multiplication by the reversible weights gives a positive
left eigenvector \(p\) of \(Q\). Since \(N\mu+b=0\), the unique slow
observable at large \(L\) is \(\sum_i p_i(x_i-\mu_i)\), at rate
\(1+O(L^{-2})\).

Both observables have a simple largest eigenvalue because only the
all-plus string attains the maximum. In a product, decay rates add,
each factor has a constant identity observable and the stationary
direction is simple. A simple slowest nonconstant observable would
therefore be a one-factor observable tensored with an identity, giving
a repeated largest eigenvalue. This contradicts simplicity under any
unitary conjugation.

Even the ring energy spectrum excludes a sum of independent one-qubit
Hamiltonians. The ground multiplicity is \(2\), and the first excited
multiplicity is \(2\binom L2\) by the two domain walls. A sum of
one-qubit energies with ground multiplicity \(2\) has one flat qubit
and first excited multiplicity at most \(2(L-1)\). On the XX chain
the energy does admit independent normal modes. Theorem~\ref{thm:product}
concerns the full channel in either case.

\section{Finite-instance verification}

The state attaining the limiting profile need not maximize the distance
at a given finite length. Small systems let us see this distinction
directly and check the frequency and sign conventions independently of
the asymptotic argument.

The accompanying \texttt{verify.py} checks finite cases of the
interaction-picture dissipator. For the rings \(L=3,4,5\) with
\(e^{2\beta J}=2\) it constructs the frequency-grouped jumps.
For the two-site XX chain it uses \(h=0\), \(e^\beta=6/5\) and the
directed monomials after cancellation in~\eqref{eq:filter}. The
energies \(5,7\) satisfy both separation conditions. The program
checks all \(4^L\) matrix units, Gibbs stationarity, detailed balance,
and the action of simultaneous flips and losses. It calculates
characteristic polynomials by Newton identities, certifies them by
integer determinant evaluations and independently reconstructs the
population polynomial from the exterior actions.

For \(L=3\) on the XX chain, writing
\((p,q,r)=(e^{\beta\epsilon_i})_{i=1}^3\), the program computes eight
sector polynomials symbolically with spectral variable
\(z=4(p+q)(q+r)\) times the eigenvalue. It checks the population
polynomial symbolically and all eight factors at the auxiliary
specialization \((2,3,5)\). The latter is an algebraic check only.
Separate floating-point tests transform the actual boundary couplings
to the occupation basis at \(L=3,4,5\) and compute the all-plus
distance on rings of lengths \(8,12,16\).

In the rational cases the script enumerates diagonal inputs and evolves
the GHZ state \((\ket{0}^{\otimes L}+\ket{1}^{\otimes L})/\sqrt{2}\)
in the spin or occupation basis. The component of the state in each
mismatch sector is a diagonal matrix times a permutation, so its trace
norm is the sum of its absolute entries. Thus~\eqref{eq:mass} bounds its
contribution by the largest absolute comparison column mass.
Summing these bounds gives an upper bound for the unrestricted
distance after including the diagonal and the factor \(1/2\).
The script encloses the distances by conditioning a Poisson expansion
on a bounded number of updates, with the omitted tail controlled
explicitly. For instance, on the five-site ring at \(t=6\) the bounds are
\[
 0.061851997\le d_5(6)\le0.066784475,
 \qquad F_a(\lambda t-\tfrac12\log 5)\simeq0.057174337 .
\]
At \(t=1/2\) on the two-site XX instance the vacuum gives about
\(0.179875\), whereas the largest diagonal distance is about \(0.309655\).
The optimality proved in Section~\ref{sec:optimize} is asymptotic.
None of these finite tests is used in the proof of the limit.

\subsection*{Formalization}

The accompanying Lean 4 archive \texttt{QGibbsCutoff} formalizes the
four main theorem-like conclusions of this paper (the cutoff profiles and
initial-state attainment for the Ising ring and open XX chain, the
product-test lemma for jumps, and the nonfactorizability theorem at every
positive time). Its statement map, \texttt{SCOPE.md}, identifies the
corresponding Lean declarations and distinguishes them from supplementary
remarks (including the spatial extension remark for resolved XX jumps),
the spectral analysis, and the finite-instance checks.

\section*{Author contributions and disclosure}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}